\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\diag}{diag}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Constrained data processing and computational hardness]{Support thresholds and computational hardness for constrained strong data processing}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={Support thresholds and computational hardness for constrained strong data processing},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
For a channel with $k$ prescribed input moments and $\ell$ additional moments required to agree between the two inputs, the strong data processing constant needs at most $2k+\ell+2$ input letters. This holds for every finite convex divergence generator strictly convex at one. No smaller bound works even for relative entropy and a strictly positive binary output channel. We give a constructive compression, a finite-dimensional test for a prescribed coefficient, and a sharp distinction between preserving a confidential output law and prescribing it. One further letter suffices for a nonlinear divergence budget. When the number of constraints can grow, even inverse-polynomial additive approximation of the relative entropy coefficient is NP-hard. Both the observed channel and the channel with prescribed output law may be strictly positive.
\end{abstract}
\maketitle

\section{Two kinds of constraints}

Use column probability vectors on a finite alphabet of size $n$. Let $W$ be a column-stochastic channel to a finite output set. Given matrices $A,B$ with $k,\ell$ rows respectively, require
\begin{equation}\label{constraints}
               Ap=Aq=b,\qquad Bp=Bq .
\end{equation}
For example, take $B$ to consist of the nonredundant rows of a second channel. Then no observer of that channel can distinguish the two input laws. The common output distribution can vary. If it is specified beforehand, its rows instead belong in $A$.

Let $f$ be finite convex on $[0,\infty)$, with $f(1)=0$, strictly convex at one in the sense that equality in Jensen at mean one forces a constant. For $p\ll q$ put $D_f(p\Vert q)=\sum_{q_i>0}q_i f(p_i/q_i)$. Define $\eta_f$ as the supremum over distinct pairs in \eqref{constraints} with $p\ll q$ of
\[
                   D_f(Wp\Vert Wq)/D_f(p\Vert q),
\]
using zero for an empty supremum. Write $D$ for relative entropy, with $f(t)=t\log t$.

\begin{theorem}\label{support}
Set $m=2k+\ell+2$. Every admissible pair has an admissible replacement supported on at most $m$ letters with at least as large a ratio. The constant $m$ is best possible for relative entropy for each $k,\ell$, even with binary output and all transition probabilities positive.
\end{theorem}

Ordentlich and Polyanskiy \cite{OP} proved the binary reduction for unrestricted inputs by fixing a likelihood ratio. We use that construction with two different kinds of affine constraints. The sharpness issue is that restriction to a proper subalphabet can force a strict loss even after taking limits toward the boundary of the simplex. Section~\ref{sec:sharp} resolves it by a noisy binary test with a unique optimal group mass. The local calculation also gives a finite decision test for arbitrary channel entries given as rational numbers.

\section{Compressing witnesses}

Fix $h_i=p_i/q_i$ on the support of $q$ and put $H=\diag(h)$. Vary $q$ to $u$ on that support and take $p'=Hu$. The admissible $u$ form the polytope
\begin{equation}\label{poly}
 u\ge0,\quad \mathbf 1^t u=h^tu=1,\quad Au=AHu=b,\quad B(H-I)u=0.
\end{equation}
The matrix of equalities has at most $m$ rows. Redundant rows may be deleted for each particular witness.

\begin{proof}[Proof of the upper bound in Theorem~\ref{support}]
At the original ratio $c$, set
\[
 G(u)=D_f(WHu\Vert Wu)-c\sum_i u_i f(h_i).
\]
This is convex by the perspective inequality. It vanishes at $q$. For support larger than the equality rank, move in both directions along a nonzero kernel vector until the first zero coordinate. Both endpoints exist by normalization. At least one endpoint has nonnegative $G$ and positive denominator. Indeed the denominator is affine, and zero denominator forces $Hu=u$ and hence $G=0$. Iterate. Each step deletes at least one letter without introducing any, and the final nonnegative value gives the desired ratio.
\end{proof}

\begin{corollary}\label{budget}
Let $g$ be a finite convex generator. The supremum of $D_g(Wp\Vert Wq)$ under \eqref{constraints}, $p\ll q$ and $D_f(p\Vert q)\le t$ requires at most $m+1$ letters. In fact every witness can be compressed while keeping its input divergence unchanged. The same conclusion holds for a nonnegative weighted sum of output divergences through different channels.
\end{corollary}
\begin{proof}
Append the equality $\sum_i u_i f(h_i)=D_f(p\Vert q)$ to \eqref{poly}. The output objective is convex along every pivot, so choose the endpoint with larger objective.
\end{proof}

For a concave information tradeoff obtained by allowing an independent public random choice of experiments with the budget imposed in expectation, the upper boundary in the plane is approximated by mixtures of at most two such compressed experiments. Indeed, for any finite mixture, maximizing its reward over the mixing probabilities with a scalar budget uses at most two positive weights by a linear programming pivot. For arbitrary integrable mixtures the same approximation follows by approximating their expectation by finite convex combinations, mixing in a zero-cost experiment if needed when $t>0$. At $t=0$ every component has zero divergence.

\section{A tangent test and constrained information}

Write $J=\begin{pmatrix}\mathbf1^t\\ A\\ B\end{pmatrix}$. On a support $S$ take a positive probability vector $u$ with $A_Su=b$ and a nonzero $v\in\ker J_S$. Subscripts restrict columns. Omit zero output rows and define
\[
 R_S(u,v)=
 \frac{\sum_y (W_Sv)_y^2/(W_Su)_y}{\sum_{i\in S} v_i^2/u_i}.
\]

\begin{theorem}\label{local}
For relative entropy the constant equals the supremum of $R_S(u,v)$ over $|S|\le m$. It is also the least $\eta\ge0$ such that
\[
                  I(U;Y)\le\eta I(U;X)
\]
for every finite $U-X-Y$ with channel $W$ and conditional input laws $p_z$ satisfying $Ap_z=b$ and $Bp_z$ constant in $z$. Binary $U$ suffices.
\end{theorem}
\begin{proof}
For $v=p-q$ integrate the second derivative of negative entropy along $q+tv$. This gives
\[
 D(p\Vert q)=\int_0^1(1-t)\sum_i v_i^2/(q_i+tv_i)\,dt ,
\]
with the endpoint interpreted by a limit. Apply the same formula to the outputs. The support bound permits restriction to $|S|\le m$, and the open segment is positive there. Conversely $p=u+\epsilon v$, $q=u$ gives the local ratio in the limit. For information, the conditional laws and their mixture satisfy \eqref{constraints}. Apply the divergence comparison and average. Equal mixing of $u+\epsilon v$ and $u-\epsilon v$ proves the reverse implication.
\end{proof}

This is the constrained analogue of the local entropy comparisons in \cite{CRS,PW,MP}. If $V$ has columns forming a basis for $\ker J_S$, a proposed constant $c$ works precisely when
\[
 V^t\left[c\diag(1/u)-W_S^t\diag(1/(W_Su))W_S\right]V\succeq0
\]
throughout each indicated open slice. For rational data including $c$, multiply by the positive product of all denominators and test the principal minors. This gives a decision algorithm using real quantifier elimination in at most $m$ variables per support. For fixed $k,\ell$ the number of supports is polynomial in the input alphabet size. The companion also gives a numerical test for one slice point and an explicit violating direction whenever the proposed constant fails there.

\section{Sharpness}\label{sec:sharp}

Create two groups $G_0,G_1$ of sizes $k+\ell+1,k+1$. In group zero use the vertices of a centered simplex of dimension $k+\ell$ for the columns of $(A^t,B^t)^t$, with the first $k$ coordinates assigned to $A$. In group one use a centered $k$-simplex for $A$ and zero for $B$. A zero-dimensional simplex consists of the origin. Set $b=0$. Let $W$ report the group bit through a binary symmetric channel of crossover $(1-\rho)/2$, with $0<\rho<1$.

\begin{proof}[Proof of sharpness in Theorem~\ref{support}]
Write $z=u(G_0)$ and $w=v(G_0)$ with denominator normalized to one. The numerator is
\[
 \frac{\rho^2 w^2}{1/4-\rho^2(z-1/2)^2}.
\]
By projection on the centered group indicator, $w^2\le z(1-z)$. The resulting bound has unique maximum $\rho^2$ at $z=1/2$. It is achieved in the tangent test by half mass on each group, uniform within groups, and scores $v_i/u_i$ equal to $1,-1$ on the two groups.

For strictness on every proper support write $v_i=\sqrt{u_i}d_i$ with $\sum_i d_i^2=1$. Allow zero coordinates in $u$ even when $d_i\ne0$. All constraints are closed in $(u,d)$, and the numerator is continuous on the resulting compact set. Equality requires $z=1/2$ and equality in the projection bound. Thus $v$ equals $u$ on one group and $-u$ on the other, up to common sign. The constraints $Au=Av=0$ force each group's mean of $A$ to vanish. Also $Bv=0$ forces the group-zero mean of $B$ to vanish. Unique barycentric coordinates give positive mass at every vertex. This excludes equality on the boundary and proves a strict gap for the finitely many proper supports.
\end{proof}

\begin{example}\label{private}
With one confidential binary output of unspecified common law and no fixed moments the threshold is three. Use two letters with confidential probabilities $0,1$ in group zero and one with probability $1/2$ in group one. No pair of letters allows a nonconstant confidentially indistinguishable binary experiment. All three together transmit the group bit with contraction coefficient $\rho^2$. A prescribed confidential probability of $1/2$ can instead require four letters, two per group, by using the fixed-moment construction.
\end{example}

\section{A complexity boundary for positive channels}

The cost of the bounded-support test cannot in general be reduced to a polynomial in both the alphabet size and the number of constraints, unless $\mathrm P=\mathrm{NP}$. We show this for just one additional channel with prescribed uniform output.

\begin{theorem}\label{hard}
For rational strictly positive channels $W,A$ on $6m$ input letters, with $A$ having $2m$ outputs, it is NP-hard to distinguish the following promised cases for the relative entropy coefficient with $Ap=Aq=\mathbf1/(2m)$ and no $B$:
\[
 \eta\ge1-\frac{1}{250m^2},
 \qquad
 \eta\le1-\frac{1}{80m^2}.
\]
In particular additive error $1/(300m^2)$ is NP-hard.
\end{theorem}
\begin{proof}
Reduce from satisfiability of a three-literal CNF with $m$ clauses \cite{GJ}. On each of two sides $L,R$ put one input per literal position. Two positions on opposite sides conflict if they carry complementary literals, or if they refer to different positions of the same clause. A choice of one position per clause per side with no cross conflict is equivalent to satisfiability. Indeed both sides then choose identical positions and the selected literals can all be set true.

For $A$, report the side and clause with probability one half. Otherwise report the other side and a uniform clause. Mix the result equally with an independent uniform output to make every entry positive. The uniform constraint says that on each side the mass is split equally among clauses, leaving the total side masses free.

First form a channel $W_0$ that reports the side with probability one half. For each conflict incident to the input, emit the symbol naming that conflict with probability $1/(6m)$. Put the remaining probability on a symbol private to the input. This is possible since the degree is at most $3m$. Finally, replace the output by an independent uniform symbol with probability $\epsilon=1/(1000m^2)$ to obtain $W$. All sizes and bit lengths are polynomial.

If satisfiable, use the compatible positions with mass $1/(2m)$ each and score $g$ equal to $1,-1$ on the respective sides. This is an admissible tangent by the freedom of the side masses. Under $W_0$ the output identifies the side. Even after replacement an estimate in $\{-1,1\}$ has mean square error at most $4\epsilon$. The tangent quotient in Theorem~\ref{local} is the variance of the conditional mean of this unit-variance score. Its lower bound follows, since the conditional mean minimizes mean square error.

Otherwise take any feasible input $u$ and any mean-zero unit-variance score $g$. Write $z=u(L)$ and let $V$ be its average within-side variance. Put $\delta=\E\Var(g\mid W_0\text{ output})$. The side symbols give $V\le2\delta$. If one side is empty this suffices. Otherwise choose the heaviest position in each clause on each side. Some selected $i,j$ conflict and have masses at least $z/(3m),(1-z)/(3m)$ respectively. Their conflict symbol gives
\[
 \delta\ge \frac1{6m}\frac{u_i u_j}{u_i+u_j}(g_i-g_j)^2
 \ge \frac{z(1-z)}{18m^2}(g_i-g_j)^2 .
\]
Let $\mu_L,\mu_R$ be the side means. Insert $g_i,g_j$ between them and square, using the sum of three squares times three. The two within-side terms after multiplication by $z(1-z)$ sum to at most $3m V$ before this factor of three. Thus
\[
 1=V+z(1-z)(\mu_L-\mu_R)^2
 \le (1+9m)V+54m^2\delta\le74m^2\delta.
\]
Independent replacement only increases the mean square prediction error. Apply the local characterization to $g_i=v_i/u_i$ after normalization. This proves the second bound.
\end{proof}

For an implementation check the companion constructs both matrices directly from signed literal positions. The reduction uses no singular transition probabilities after the final mixing step. By Theorem~\ref{local} the same hardness applies when the test variable in the mutual information comparison is required to be binary.

\end{document}